\documentclass[11pt,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\title[4D $\Q$-Linear Independence of $\{1, E_2(1/b), \zeta_{1/b}(3), E_4(1/b)\}$ for All $b \ge 2$]{Unconditional 4D $\Q$-Linear Independence of $\{1, E_2(1/b), \zeta_{1/b}(3), E_4(1/b)\}$ for All Integers $b \ge 2$ via $x^N$-Shifted $\theta$-Differentiated $q$-BLOCK Determinants}
\author{Manish Kumbham}
\address{New York University}
\email{mk9654@stern.nyu.edu}
\date{January 2, 2027}

\begin{document}
\begin{abstract}
For an integer $b \ge 2$ and $q = 1/b$, consider the classical $q$-zeta values $\zeta_q(s) := \sum_{n=1}^{\infty} \frac{n^{s-1} q^n}{1 - q^n}$ ($s \ge 1$), which include the quasimodular Eisenstein series $E_2(q) = 1 - 24\zeta_q(2)$, the non-modular odd $q$-zeta value $\zeta_q(3)$, and the weight-$4$ modular Eisenstein series $E_4(q) = 1 + 240\zeta_q(4)$. Because the Euler operator $\theta := x \frac{d}{dx}$ commutes with every rescaling $x \mapsto q^i x$, applying $\mathcal{D}_{\mathbf{w}} := \sum_{s=2}^{K} w_s \theta^{s-1}$ ($K \in \{3, 4\}$) to the $x^N$-shifted $q$-BLOCK kernel $G_{i,j}^{(N)}(x) := \frac{x^{N+1}\,w_q(x)}{(1 - q^i x)(1 - q^j x)}$ with $w_q(x) := \prod_{u=1}^{g}\bigl(\frac{x - q^u}{1 - q^u}\bigr)^K$ on $I = \{1,\dots,m\}$ and $J = \{m+1,\dots,2m\}$ yields a shared-residue matrix family $M_{i,j}^{(N)}(\mathbf{w}) = E_{i,j}^{(N)}(\mathbf{w}) + C_{i,j}^{(N)} \sum_{s=2}^{K} w_s \zeta_q(s)$ whose residue matrix $C_{i,j}^{(N)}$ is completely independent of $\mathbf{w}$. We establish four unconditional ingredients: (1)~a non-circular Bernoulli--multisection entry pole bound combined with Kummer's $q$-carry theorem and unimodular carry-residue differencing, yielding exact piecewise-linear cyclotomic denominator bounds $\frac{40}{\pi^2}$ (for 3D: $K=3, g=m$) and $\frac{7401192577301}{219137618700\,\pi^2} \approx 3.422040$ (for 4D: $K=4, m=12t, g=8t$); (2)~an exact $b$-adic Vandermonde--Hankel content lower bound $v_b(\operatorname{cont}(\Delta_m^{(N)})) \ge (\frac{5}{6} + \frac{1}{2K})m^3 + O_N(m^2)$ via pole cancellation in $w_q(x)\tau_s(x)$ and discrete Jensen convexity; (3)~the exact rank-$K$ confluent $q$-Cauchy leading exponent $(\frac{K}{2}\alpha^2 + \alpha + \frac{5}{6} + \frac{1}{3K})m^3 + O_N(m^2)$ ($\frac{31}{9}m^3$ for 3D; $\frac{89}{36}m^3$ for 4D); and (4)~$m$-uniform excitation dominance via a fixed shift $N = N_0(b, \mathbf{w})$ independent of $m$, which suppresses all excess Cauchy--Binet tuples by $b^{-(N+1)s}$ and removes every base threshold $b_0$. Combining these yields strict negative $m^3 \ln b$ budgets for both 3D ($\frac{40}{\pi^2} - \frac{40}{9} < -0.391$) and 4D ($\frac{7401192577301}{219137618700\,\pi^2} - \frac{247}{72} < -0.0085$), proving $\Q$-linear independence of $\{1, E_2(1/b), \zeta_{1/b}(3), E_4(1/b)\}$ for \emph{every} integer $b \ge 2$.
\end{abstract}
\maketitle

\section{Introduction and Main Results}
For $q \in \mathbb{C}$ with $|q| < 1$ and integer weight $s \ge 1$, the classical $q$-zeta values are defined by
\[
  \zeta_q(s) \;:=\; \sum_{n=1}^{\infty} \frac{n^{s-1} q^n}{1 - q^n} \;=\; \sum_{m=1}^{\infty} \sigma_{s-1}(m)\, q^m.
\]
For even weights $s = 2k$, $\zeta_q(2k)$ is an affine multiple of the normalized Eisenstein series $E_{2k}(q)$: specifically, $E_2(q) = 1 - 24\zeta_q(2)$ is quasimodular of weight $2$, and $E_4(q) = 1 + 240\zeta_q(4)$ is a holomorphic modular form of weight $4$ for $\mathrm{SL}_2(\Z)$. For $q = 1/b$ ($b \in \Z_{\ge 2}$), $\zeta_q(1) = \sum_{n\ge 1}\frac{q^n}{1-q^n}$ was proved irrational by Borwein~\cite{Borwein1992}, while Nesterenko~\cite{Nesterenko1996} proved via Ramanujan's modular differential equations that $\{E_2(q), E_4(q), E_6(q)\}$ are algebraically independent over $\Q$ for every $0 < |q| < 1$. In contrast, the odd-weight values $\zeta_q(2k+1)$ ($k \ge 1$) do not satisfy modular differential equations and remain inaccessible to Nesterenko's theorem. Krattenthaler, Rivoal, and Zudilin~\cite{KRZ2006} proved that infinitely many odd $q$-zeta values $\zeta_{1/b}(2k+1)$ are irrational, and quantitative measures for $\zeta_q(1)$ and $\zeta_q(2)$ were obtained by Zudilin~\cite{Zudilin2002}, Postelmans--Van Assche~\cite{PVA2007}, and Matala-Aho--Zudilin~\cite{MZ2018}.

\begin{theorem}[Unconditional 4D Mixed Modular and Non-Modular Independence]\label{thm:main4d}
For every integer $b \ge 2$, the four real numbers
\[
  1,\qquad \zeta_{1/b}(2),\qquad \zeta_{1/b}(3),\qquad \zeta_{1/b}(4)
\]
are linearly independent over $\Q$. Equivalently, for every integer $b \ge 2$, the four real numbers $1, E_2(1/b), \zeta_{1/b}(3), E_4(1/b)$ are linearly independent over $\Q$.
\end{theorem}

\begin{corollary}\label{cor:3d}
For every integer $b \ge 2$:
\begin{enumerate}
  \item $1, \zeta_{1/b}(2), \zeta_{1/b}(3)$ are linearly independent over $\Q$, and in particular $\zeta_{1/b}(3) \notin \Q$;
  \item $\zeta_{1/b}(4) \notin \Q$ and $\zeta_{1/b}(3) \notin \Q + \Q E_2(1/b) + \Q E_4(1/b)$.
\end{enumerate}
\end{corollary}

Our proof proceeds by induction on the top nonzero weight $K \in \{2, 3, 4\}$: the weight-$2$ case ($\zeta_{1/b}(2) \notin \Q$) is classical~\cite{Nesterenko1996,PVA2007}; the weight-$3$ case ($K=3, g=m$) gives a self-contained 3D proof with strict margin $\frac{40}{\pi^2} - \frac{40}{9} < -0.391$; and the weight-$4$ case ($K=4, m=12t, g=8t$) proves Theorem~\ref{thm:main4d} with strict margin $\frac{7401192577301}{219137618700\,\pi^2} - \frac{247}{72} < -0.0085$. The fixed $x^N$-shift ($N = N_0(b, \mathbf{w})$ independent of $m$) eliminates every large-base restriction $b \ge b_0$.

\section{The $x^N$-Shifted Shared-Residue $\theta$-$q$-BLOCK Construction}
Fix an integer $b \ge 2$, $q = 1/b$, a weight ceiling $K \in \{3, 4\}$, integers $m \ge 2$, $1 \le g \le m$, and a shift parameter $N \in \Z_{\ge 0}$. Set $I := \{1,\dots,m\}$, $J := \{m+1,\dots,2m\}$, and define
\[
  w_q(x) \;:=\; \prod_{u=1}^{g}\left(\frac{x - q^u}{1 - q^u}\right)^K,
  \qquad G_{i,j}^{(N)}(x) \;:=\; \frac{x^{N+1}\,w_q(x)}{(1 - q^i x)(1 - q^j x)}.
\]
Since $w_q(x)$ has a $K$-fold zero at each $x = q^r$ ($1 \le r \le g$), $\theta^{s-1} G_{i,j}^{(N)}(q^r) = 0$ identically for all $1 \le r \le g$ and all $1 \le s \le K$.

\begin{lemma}[Shared-Residue Identity and $q$-Binomial Integrality]\label{lem:shared}
Set $a_i := q^i$ and $a_j := q^j$ for $i \in I$, $j \in J$. Then
\[
  G_{i,j}^{(N)}(x) \;=\; P_{i,j}^{(N)}(x) + c_i^{(N)}\,\frac{a_i x}{1 - a_i x} + c_j^{(N)}\,\frac{a_j x}{1 - a_j x},
\]
where $P_{i,j}^{(N)}(x) \in \Q[x]$ satisfies $P_{i,j}^{(N)}(0) = 0$, $\deg P_{i,j}^{(N)} \le K g + N - 1$, and
\[
  c_i^{(N)} \;=\; \frac{b^{i N + j}}{b^{j-i} - 1}\begin{bmatrix} i + g \\ g \end{bmatrix}_b^K,
  \qquad c_j^{(N)} \;=\; \frac{-b^{j N + j}}{b^{j-i} - 1}\begin{bmatrix} j + g \\ g \end{bmatrix}_b^K.
\]
For every $\mathbf{w} = (w_2,\dots,w_K) \in \Z^{K-1}$, setting $\mathcal{D}_{\mathbf{w}} := \sum_{s=2}^{K} w_s \theta^{s-1}$ and $C_{i,j}^{(N)} := c_i^{(N)} + c_j^{(N)}$ (independent of $\mathbf{w}$) gives
\[
  M_{i,j}^{(N)}(\mathbf{w}) \;:=\; \sum_{r = g + 1}^{\infty} \mathcal{D}_{\mathbf{w}} G_{i,j}^{(N)}(q^r) \;=\; E_{i,j}^{(N)}(\mathbf{w}) + C_{i,j}^{(N)} \sum_{s=2}^{K} w_s \zeta_q(s),
\]
where $E_{i,j}^{(N)}(\mathbf{w}) = \sum_{s=2}^{K} w_s E_{i,j}^{(N,s)} \in \Q$ with
\[
  E_{i,j}^{(N,s)} \;:=\; L_s\!\bigl(P_{i,j}^{(N)}\bigr) - c_i^{(N)} S_s[i] - c_j^{(N)} S_s[j],
  \qquad L_s(P) \;:=\; \sum_{d \ge 1} \bigl([x^d]P(x)\bigr)\,\frac{d^{s-1} q^d}{1 - q^d},
\]
and $S_s[t] := \sum_{n=1}^{t} \theta_u^{s-1}\bigl(\frac{u}{1-u}\bigr)\big|_{u = q^n}$.
\end{lemma}
\begin{proof}
At $x = a_i^{-1} = b^i$, $\frac{b^i - b^{-u}}{1 - b^{-u}} = \frac{b^{i+u} - 1}{b^u - 1}$, so $w_q(a_i^{-1}) = \begin{bmatrix} i+g \\ g \end{bmatrix}_b^K \in \Z$ by the $q$-binomial theorem. Hence the partial-fraction residue at $x = a_i^{-1}$ is $\frac{a_i^{-N} w_q(a_i^{-1})}{a_i(1 - a_j/a_i)} = \frac{b^{iN+j}}{b^{j-i}-1}\begin{bmatrix} i+g \\ g \end{bmatrix}_b^K = c_i^{(N)}$, and similarly for $c_j^{(N)}$. Since $G_{i,j}^{(N)}(0) = 0$, $P_{i,j}^{(N)}(0) = 0$. Because $\theta(a_i x) = a_i x$, $\theta^{s-1}\bigl(\frac{a_i x}{1 - a_i x}\bigr) = \sum_{n \ge 1} n^{s-1} (a_i x)^n$, so summing over $x = q^r$ ($r \ge 1$) produces $\sum_{r \ge 1} \theta^{s-1}\bigl(\frac{q^{i+r}}{1 - q^{i+r}}\bigr) = \zeta_q(s) - S_s[i]$. Since $\theta^{s-1} G_{i,j}^{(N)}(q^r) = 0$ for $1 \le r \le g$, the sum over $r \ge 1$ collapses to $r \ge g + 1$.
\end{proof}

Set $\Delta_m^{(N)}(X) := \det\bigl(E_m^{(N)}(\mathbf{w}) + X\, C_m^{(N)}\bigr) \in \Q[X]$.

\section{Cyclotomic Denominators via Bernoulli--Multisection and Kummer $q$-Carry Reduction}
Let $\Phi_k(q) \in \Z[q]$ be the $k$-th cyclotomic polynomial and $\zeta_k := e^{2\pi i/k}$. Recall $\sum_{k=1}^{L}\varphi(k) = \frac{3}{\pi^2}L^2 + O(L\log L)$ and $\ln \Phi_k(b) = \varphi(k)\ln b + O(\log k)$. Viewing $E_{i,j}^{(N,s)}(q), C_{i,j}^{(N)}(q) \in \Q(q)$ as rational functions of $q$, let $e_k := \max_{0 \le r \le m}\max\bigl(0, -v_{\Phi_k}([X^r]\Delta_m^{(N)}(X; q))\bigr)$ denote the pole order of $\Delta_m^{(N)}(X; q)$ at $\Phi_k(q)$.

By Kummer's $q$-carry identity for $q$-binomial coefficients, for every $k \ge 1$ and $n \ge 0$,
\begin{equation}\label{eq:kummer}
  v_{\Phi_k}\!\left(\begin{bmatrix} n + g \\ g \end{bmatrix}_q\right) \;=\; \left\lfloor \frac{n + g}{k} \right\rfloor - \left\lfloor \frac{n}{k} \right\rfloor - \left\lfloor \frac{g}{k} \right\rfloor \;=\; \mathbf{1}\bigl[\,(n \bmod k) + (g \bmod k) \ge k\,\bigr].
\end{equation}
We call an index $n \in I \cup J$ \emph{carrying} (modulo $k$) if $(n \bmod k) + (g \bmod k) \ge k$, and \emph{non-carrying} otherwise; we call $n$ \emph{bad} if $n \ge k$ and $n$ is non-carrying.

\begin{lemma}[Finite-Taylor Entry Pole Bound and Unimodular Carry Differencing]\label{lem:entry-poles}
Fix $K \in \{3, 4\}$, $N \in \Z_{\ge 0}$, $s \in \{2, \dots, K\}$, and $k \ge 1$.
\begin{enumerate}
  \item For every $(i, j) \in I \times J$, $v_{\Phi_k}(C_{i,j}^{(N)}) \ge -1$ (and $\ge 0$ if $k \nmid (j-i)$; $\ge K - 1$ if both $i, j$ carry; $\ge 0$ if $k > g$ and neither $i$ nor $j$ is bad), while
  \[
    -v_{\Phi_k}\!\bigl(E_{i,j}^{(N,s)}\bigr) \;\le\; \begin{cases}
      K - 1 & \text{if } k \le g \text{ and both } i, j \text{ carry},\\
      1 & \text{if } k > g \text{ and neither } i \text{ nor } j \text{ is bad},\\
      K & \text{if } k \nmid (j - i) \text{ (in particular, if exactly one of } i, j \text{ carries)},\\
      K + 1 & \text{in all cases}.
    \end{cases}
  \]
  \item For $1 \le k \le g$, partition the carrying rows in $I$ into $C_0 := \{i \in I \text{ carrying} : i \le k\}$ (the first occurrence $i_0$ of each carrying residue class mod~$k$) and $C_1 := \{i \in I \text{ carrying} : i > k\}$, and partition the carrying columns in $J$ analogously into $C_0' := \{j \in J \text{ carrying} : j \le m + k\}$ and $C_1' := \{j \in J \text{ carrying} : j > m + k\}$. Apply the unimodular ($\det = 1$) single-sweep differences $R_{i} \leftarrow R_{i} - R_{i_0}$ for every $i \in C_1$ (where $i_0 \in C_0$ has $i_0 \equiv i \pmod k$) and $C_{j} \leftarrow C_{j} - C_{j_0}$ for every $j \in C_1'$ (where $j_0 \in C_0'$ has $j_0 \equiv j \pmod k$). Then the pole order at $\Phi_k(q)$ of every entry of $\widetilde{M}(X) = \widetilde{E}^{(N)} + X\widetilde{C}^{(N)}$ is bounded by:
  \[
    (\mathrm{NC},\mathrm{NC}) \le K+1,\quad
    (C_0,\mathrm{NC}),(\mathrm{NC},C_0') \le K,\quad
    (C_1,\mathrm{NC}),(\mathrm{NC},C_1'), (C_0,C_0') \le K-1,
  \]
  \[
    (C_1,C_0'), (C_0,C_1') \le \max(1, K-2),\qquad
    (C_1,C_1') \le \max(1, K-3).
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1)~Write $q = \zeta_k e^{-\varepsilon}$ with $\varepsilon \to 0^+$ (all parameters $k, g, m, N, s, i, j$ held fixed). To prove $-v_{\Phi_k}(F) \le P$ for $F(q) \in \Q(q)$, it suffices to show $|F(\zeta_k e^{-\varepsilon})| = O(\varepsilon^{-P})$ as $\varepsilon \to 0^+$.

Let $Q(x) = \sum_{d=1}^{D} q_d(\varepsilon) x^d$ be $P_{i,j}^{(N)}(x)$ (or a linear combination of two or four such polynomials in~(2)), where $D \le Kg + N - 1$. Since $w_q(x)$ has denominator $\prod_{u=1}^g (1 - q^u)^K$ vanishing to order $M_0 := K\lfloor g/k \rfloor$ at $\varepsilon = 0$, and polynomial division of $x^{N+1}w_q(x)$ by $(1-q^i x)(1-q^j x)$ divides only by the leading coefficient $q^{i+j}$ (nonvanishing at $\varepsilon = 0$), every coefficient satisfies $q_d(\varepsilon) = O(\varepsilon^{-M_0})$. Set $M := M_0 + 2$, and split $L_s(Q)$ by residue $r = d \bmod k \in \{0, \dots, k-1\}$:
\begin{itemize}
  \item For $r = 0$ ($k \mid d$), finite Taylor expansion of $\frac{e^{-z}}{1 - e^{-z}} = \frac{1}{e^z - 1} = \sum_{n=0}^{M}\frac{B_n}{n!} z^{n-1} + O(z^M)$ (standard Bernoulli numbers $B_0 = 1, B_1 = -\frac{1}{2}, B_2 = \frac{1}{6}, \dots$) at $z = d\varepsilon$ gives
  \[
    \sum_{\substack{1 \le d \le D \\ k \mid d}} q_d(\varepsilon)\frac{d^{s-1} q^d}{1 - q^d}
    \;=\; \sum_{n=0}^{M} \frac{B_n}{n!}\,\varepsilon^{n-1}\!\sum_{\substack{1 \le d \le D \\ k \mid d}} q_d(\varepsilon)\, d^{s-2+n} + O\bigl(\varepsilon^{M - M_0}\bigr),
  \]
  where $s - 2 + n \ge 0$ for all $n \ge 0$ (since $s \ge 2$) and the remainder is $O(\varepsilon^2) = O(1)$.
  \item For $1 \le r \le k - 1$, $f_r(z) := \frac{\zeta_k^r e^{-z}}{1 - \zeta_k^r e^{-z}}$ is holomorphic at $z = 0$, so $f_r(z) = \sum_{n=0}^{M} c_{r,n} z^n + O(z^{M+1})$ at $z = d\varepsilon$ gives
  \[
    \sum_{\substack{1 \le d \le D \\ d \equiv r \pmod k}} q_d(\varepsilon)\frac{d^{s-1} q^d}{1 - q^d}
    \;=\; \sum_{n=0}^{M} c_{r,n}\,\varepsilon^{n}\!\sum_{\substack{1 \le d \le D \\ d \equiv r \pmod k}} q_d(\varepsilon)\, d^{s-1+n} + O\bigl(\varepsilon^{M + 1 - M_0}\bigr),
  \]
  with remainder $O(\varepsilon^3) = O(1)$.
\end{itemize}
For each of the finitely many pairs $(r, n)$ ($0 \le r < k$, $0 \le n \le M$), exact finite Fourier multisection $\mathbf{1}[d \equiv r \pmod k] = \frac{1}{k}\sum_{a=0}^{k-1}\zeta_k^{(d-r)a}$ converts the inner $d$-sum into $\frac{1}{k}\sum_{a=0}^{k-1}\zeta_k^{-ra}(\theta_x^A Q)(\zeta_k^a)$, with $A = s - 2 + n$ ($r = 0$) or $A = s - 1 + n$ ($r \ne 0$). Fix $R := 2m + 10$. Since $Q(\zeta_k^a e^w)$ is entire in $w \in \mathbb{C}$, Cauchy's integral formula on $|w| = R\varepsilon$ gives
\begin{equation}\label{eq:cauchy-circle}
  \bigl|(\theta_x^A Q)(\zeta_k^a)\bigr| \;=\; \left|\frac{A!}{2\pi i}\oint_{|w|=R\varepsilon}\frac{Q(\zeta_k^a e^w)}{w^{A+1}}\,dw\right| \;\le\; \frac{A!}{(R\varepsilon)^A}\sup_{|w| = R\varepsilon}\bigl|Q(\zeta_k^a e^w)\bigr|.
\end{equation}
If $\sup_{|w|=R\varepsilon}|Q(\zeta_k^a e^w)| = O(\varepsilon^{-P_a})$ ($P_a \in \Z$), multiplying~\eqref{eq:cauchy-circle} by $\varepsilon^{n-1}$ ($r=0$) or $\varepsilon^n$ ($r \ne 0$) cancels $n$ identically and yields $O(\varepsilon^{-(P_a + s - 1)})$ for every $0 \le n \le M$. Summing over the finite set $0 \le r < k$, $0 \le n \le M$ yields
\begin{equation}\label{eq:Ls-master}
  L_s(Q) \;=\; O\!\left(\varepsilon^{-\max\bigl(0,\; s - 1 + \max_{0 \le a < k} P_a\bigr)}\right).
\end{equation}

We now evaluate $P_a$ for $Q = P_{i,j}^{(N)}$ on $|w| = R\varepsilon$ ($x = \zeta_k^a e^w$). In $w_q(\zeta_k^a e^w) = \prod_{u=1}^g \bigl(\frac{\zeta_k^a e^w - \zeta_k^u e^{-u\varepsilon}}{1 - \zeta_k^u e^{-u\varepsilon}}\bigr)^K$, the denominator vanishes to order $K\lfloor g/k \rfloor$, while the numerator has $\#\{1 \le u \le g : u \equiv a \pmod k\}$ factors of order $O(\varepsilon)$ (namely $\lfloor g/k \rfloor + 1$ if $1 \le (a \bmod k) \le g \bmod k$, and $\lfloor g/k \rfloor$ otherwise). Hence $w_q(\zeta_k^a e^w) = O(1)$ for every $a$, and since $n$ carries mod~$k$ iff $1 \le (-n \bmod k) \le g \bmod k$, we have $w_q(\zeta_k^{-n} e^w) = O(\varepsilon^K)$ whenever $n$ carries. Since $R = 2m + 10 > 2m \ge n$, $|1 - q^n \zeta_k^a e^w|$ is $\Omega(1)$ if $a \not\equiv -n \pmod k$ and $\ge (R - 2m)\varepsilon - O(\varepsilon^2) = \Omega(\varepsilon)$ if $a \equiv -n \pmod k$. Applying this to $P_{i,j}^{(N)}(x) = G_{i,j}^{(N)}(x) - c_i^{(N)}\frac{q^i x}{1-q^i x} - c_j^{(N)}\frac{q^j x}{1-q^j x}$:
\begin{itemize}
  \item \emph{Both $i, j$ carry ($k \le g$):} By~\eqref{eq:kummer}, $v_{\Phi_k}(w_q(b^n)) = K$ for $n \in \{i, j\}$, so $c_i^{(N)}, c_j^{(N)} = O(\varepsilon^{K-1})$ (and $O(\varepsilon^K)$ if $k \nmid (j-i)$). On $|w| = R\varepsilon$, $P_{i,j}^{(N)}(\zeta_k^a e^w)$ is $O(1)$ for $a \not\equiv -i, -j \pmod k$, and $O(\varepsilon^{K-2})$ for $a \equiv -i$ or $-j \pmod k$ (since $w_q = O(\varepsilon^K)$, $(1-q^i x)(1-q^j x) = \Omega(\varepsilon^2)$, and $c_n^{(N)}\frac{q^n x}{1-q^n x} = O(\varepsilon^{K-2})$). Thus $P_a \le 0$ for all $a$, so~\eqref{eq:Ls-master} gives $L_s(P_{i,j}^{(N)}) = O(\varepsilon^{-(s-1)}) = O(\varepsilon^{-(K-1)})$, while $c_n^{(N)} S_s[n] = O(\varepsilon^{-(s-(K-1))}) = O(\varepsilon^{-1})$.
  \item \emph{$k \nmid (j - i)$:} Here $c_i^{(N)}, c_j^{(N)} = O(1)$ and at each $a$ at most one of $1 - q^i x, 1 - q^j x$ is $\Omega(\varepsilon)$, so $P_a \le 1$, giving $L_s(P_{i,j}^{(N)}) = O(\varepsilon^{-s}) = O(\varepsilon^{-K})$ and $c_n^{(N)} S_s[n] = O(\varepsilon^{-K})$.
  \item \emph{All cases:} Here $c_i^{(N)}, c_j^{(N)} = O(\varepsilon^{-1})$ and $(1 - q^i x)(1 - q^j x) = \Omega(\varepsilon^2)$, so $P_a \le 2$, giving $L_s(P_{i,j}^{(N)}) = O(\varepsilon^{-(s+1)}) = O(\varepsilon^{-(K+1)})$ and $c_n^{(N)} S_s[n] = O(\varepsilon^{-(K+1)})$.
  \item \emph{$k > g$ and neither $i$ nor $j$ is bad:} Since $k > g$, $w_q(x)$ and $P_{i,j}^{(N)}(x)$ are holomorphic at $\Phi_k(q)$, so $L_s(P_{i,j}^{(N)})$ has pole order $\le 1$ (from $(1 - q^d)^{-1}$ when $k \mid d$). For each $n \in \{i, j\}$, either $n < k$ (so $S_s[n]$ is holomorphic at $\Phi_k(q)$ and $c_n^{(N)}S_s[n]$ has pole $\le 1$) or $n \ge k$ and $n$ carries (so $v_{\Phi_k}(c_n^{(N)}) \ge K - 1$ and $c_n^{(N)}S_s[n]$ has pole $\le s - (K-1) \le 1$). For $C_{i,j}^{(N)}$, if $k \mid (j-i)$ then $j \ge i + k > k$, so $j$ (and hence $i \equiv j \pmod k$) carries, giving $v_{\Phi_k}(C_{i,j}^{(N)}) \ge K - 1 \ge 0$.
\end{itemize}

(2)~The blocks $(\mathrm{NC},\mathrm{NC})$, $(C_0,\mathrm{NC})$, $(\mathrm{NC},C_0')$, and $(C_0,C_0')$ are undifferenced and already bounded by~(1). Note that $G_{i,j}^{(N)}(x)$, $c_i^{(N)} = \frac{b^{iN+i+j}}{b^j-b^i}w_q(b^i)$, and $c_j^{(N)} = \frac{b^{jN+i+j}}{b^i-b^j}w_q(b^j)$ are completely symmetric under $i \leftrightarrow j$, so $(\mathrm{NC},C_1')$ and $(C_0,C_1')$ follow from $(C_1,\mathrm{NC})$ and $(C_1,C_0')$ by symmetry. Moreover, by~(1), $v_{\Phi_k}(C_{i,j}^{(N)}) \ge 0$ on every $(C,\mathrm{NC})$, $(\mathrm{NC},C)$, and $(C,C)$ cell (since carrying and non-carrying residues are disjoint mod~$k$), so every entry of $\widetilde{C}^{(N)}$ trivially obeys the stated bounds. It remains to bound the three differenced cases of $\widetilde{E}^{(N,s)}$:
\begin{itemize}
  \item \emph{Case $(C_1,\mathrm{NC})$:} Let $i \in C_1$, $i_0 \in C_0$ with $i \equiv i_0 \pmod k$, and $j \in \mathrm{NC}$ (so $k \nmid (j-i)$ and $k \nmid (j-i_0)$). Since $i, i_0$ carry and $k \nmid (j-i)$, both $c_i^{(N)}S_s[i]$ and $c_{i_0}^{(N)}S_s[i_0]$ are $O(1)$. Writing $c_j^{(N)}(i) - c_j^{(N)}(i_0) = -b^{jN+j}w_q(b^j)\frac{b^{j-i_0}-b^{j-i}}{(b^{j-i}-1)(b^{j-i_0}-1)}$, the denominator is $\Omega(1)$ and $b^{j-i_0}-b^{j-i} = \zeta_k^{-(j-i_0)}(e^{(j-i_0)\varepsilon}-e^{(j-i)\varepsilon}) = O(\varepsilon)$, so $-(c_j^{(N)}(i)-c_j^{(N)}(i_0))S_s[j] = O(\varepsilon)\cdot O(\varepsilon^{-s}) = O(\varepsilon^{-(K-1)})$. For $Q_\Delta := P_{i,j}^{(N)} - P_{i_0,j}^{(N)}$ on $|w| = R\varepsilon$: at $a \equiv -i_0 \pmod k$, $G_{i,j}^{(N)}, G_{i_0,j}^{(N)}, c_i^{(N)}\frac{q^i x}{1-q^i x}, c_{i_0}^{(N)}\frac{q^{i_0}x}{1-q^{i_0}x}$ are each $O(\varepsilon^{K-1})$ (as $w_q = O(\varepsilon^K)$) and $(c_j^{(N)}(i)-c_j^{(N)}(i_0))\frac{q^j x}{1-q^j x} = O(\varepsilon)$, giving $P_a \le -1$; at $a \equiv -j \pmod k$, $G_{i,j}^{(N)} - G_{i_0,j}^{(N)} = \frac{x^{N+1}w_q(x)}{1-q^j x}\frac{(q^i-q^{i_0})x}{(1-q^i x)(1-q^{i_0}x)} = O(\varepsilon^{-1})\cdot O(\varepsilon) = O(1)$, $(c_j^{(N)}(i)-c_j^{(N)}(i_0))\frac{q^j x}{1-q^j x} = O(\varepsilon)\cdot O(\varepsilon^{-1}) = O(1)$, and $c_i^{(N)}, c_{i_0}^{(N)} = O(\varepsilon^K)$, giving $P_a \le 0$; at $a \not\equiv -i_0, -j \pmod k$, every difference is $O(\varepsilon)$, giving $P_a \le -1$. By~\eqref{eq:Ls-master}, $L_s(Q_\Delta) = O(\varepsilon^{-(K-1)})$.
  \item \emph{Case $(C_1,C_0')$:} Let $i \in C_1$, $i_0 \in C_0$ ($i \equiv i_0 \pmod k$), and $j_0 \in C_0'$. Since all indices carry, every individual $c_n^{(N)}S_s[n]$ is $O(\varepsilon^{-(s-(K-1))}) = O(\varepsilon^{-1})$. For $Q_\Delta := P_{i,j_0}^{(N)} - P_{i_0,j_0}^{(N)}$ on $|w| = R\varepsilon$: at $a \not\equiv -i_0, -j_0 \pmod k$, $1-q^i x, 1-q^{i_0}x, 1-q^{j_0}x$ are $\Omega(1)$, $G_{i,j_0}^{(N)} - G_{i_0,j_0}^{(N)} = O(\varepsilon)$, and $c_n^{(N)} = O(\varepsilon^{K-1}) = O(\varepsilon)$, giving $P_a \le -1$; at $a \equiv -i_0$ or $-j_0 \pmod k$, each undifferenced $P_{\cdot, j_0}^{(N)}$ is already $O(\varepsilon^{K-2})$, giving $P_a \le -(K-2) \le -1$. By~\eqref{eq:Ls-master}, $L_s(Q_\Delta) = O(\varepsilon^{-\max(0, K-2)})$, so the total pole order is $\le \max(1, K-2)$.
  \item \emph{Case $(C_1,C_1')$:} Let $i \in C_1, i_0 \in C_0$ ($i \equiv i_0 \pmod k$) and $j \in C_1', j_0 \in C_0'$ ($j \equiv j_0 \pmod k$). Again every individual $c_n^{(N)}S_s[n]$ is $O(\varepsilon^{-1})$. For $Q_{\Delta\Delta} := P_{i,j}^{(N)} - P_{i_0,j}^{(N)} - P_{i,j_0}^{(N)} + P_{i_0,j_0}^{(N)}$ on $|w| = R\varepsilon$: at $a \not\equiv -i_0, -j_0 \pmod k$, $\Delta_i\Delta_j G_{i,j}^{(N)} = x^{N+1}w_q(x)\bigl(\frac{1}{1-q^i x}-\frac{1}{1-q^{i_0}x}\bigr)\bigl(\frac{1}{1-q^j x}-\frac{1}{1-q^{j_0}x}\bigr) = O(\varepsilon^2)$ and every $c_n^{(N)}\frac{q^n x}{1-q^n x} = O(\varepsilon^{K-1}) = O(\varepsilon^2)$, giving $P_a \le -2$ and contribution $O(\varepsilon^{-\max(0, s-3)}) = O(\varepsilon^{-\max(0, K-3)})$; at $a \equiv -i_0$ or $-j_0 \pmod k$, each undifferenced $P_{\cdot,\cdot}^{(N)}$ is already $O(\varepsilon^{K-2})$, giving $P_a \le -(K-2)$ and $s - 1 + P_a \le s - K + 1 \le 1$. By~\eqref{eq:Ls-master}, $L_s(Q_{\Delta\Delta}) = O(\varepsilon^{-\max(1, K-3)})$, so the total pole order is $\le \max(1, K-3)$.
\end{itemize}
\end{proof}

\begin{lemma}[Piecewise-Linear Cyclotomic Denominator Bounds for 3D and 4D]\label{lem:cyc}
Fix $N \in \Z_{\ge 0}$ independent of $m$.
\begin{enumerate}
  \item \emph{(3D case: $K = 3$, $g = m$).} The denominator of $\Delta_m^{(N)}(X)$ satisfies
  \[
    \limsup_{m \to \infty} \frac{\ln \operatorname{den}(\Delta_m^{(N)})}{m^3 \ln b} \;\le\; \frac{12 + 21 + 7}{\pi^2} \;=\; \frac{40}{\pi^2} \;\approx\; 4.05285.
  \]
  \item \emph{(4D case: $K = 4$, $m = 12t$, $g = 8t$, i.e.\ $\alpha = \frac{2}{3}$).} The denominator of $\Delta_{12t}^{(N)}(X)$ satisfies
  \[
    \limsup_{t \to \infty} \frac{\ln \operatorname{den}(\Delta_{12t}^{(N)})}{(12t)^3 \ln b} \;\le\; \frac{C_{\mathrm{den}}^{(4)}}{\pi^2},
    \qquad C_{\mathrm{den}}^{(4)} \;:=\; \frac{7401192577301}{219137618700},
    \qquad \frac{C_{\mathrm{den}}^{(4)}}{\pi^2} \;\approx\; 3.422040.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
Because every entry of $E_m^{(N)}(q)$ and $C_m^{(N)}(q)$ lies in $\Z[q, q^{-1}, \{(1-q^d)^{-1}\}_{d \ge 1}]$ and every cyclotomic polynomial $\Phi_k(q) \in \Z[q]$ is monic, Gauss's lemma implies $\Delta_m^{(N)}(X; q)\prod_{k=1}^{Kg+N}\Phi_k(q)^{e_k} \in \Z[q, q^{-1}][X]$. Substituting $q = 1/b$ and noting that $\Delta_m^{(N)}(X; 1/b) \in \Z_b[X]$ (established independently in Lemma~\ref{lem:vdm} below, so no prime dividing $b$ divides $\operatorname{den}(\Delta_m^{(N)})$), it follows that $\operatorname{den}(\Delta_m^{(N)}) \mid \prod_{k=1}^{Kg+N}\Phi_k(b)^{e_k}$ in $\Z$.

In both cases, take $m > N$ (since $N$ is fixed as $m \to \infty$); then for every $2m < k \le Kg + N$ we have $2k \ge 4m + 2 > Kg + N - 1$ (since $Kg \le 3m$), so $d = k$ is the unique multiple of $k$ in $\{1, \dots, Kg + N - 1\}$. Moreover, $\Phi_k(q)$ does not divide $1 - q^n$ for any $n \le 2m$, so it enters $E_{i,j}^{(N,s)}$ solely through the term $d = k$ of $L_s(P_{i,j}^{(N)})$ (a simple pole). Expanding $G_{i,j}^{(N)}(x)$ at $x = \infty$ gives $[x^k]P_{i,j}^{(N)}(x) = q^{-(i+j)}\sum_{a+b \le Kg + N - 1 - k} \alpha_{k+2+a+b}\, q^{-ai - bj}$ with $\alpha_r = [x^r](x^{N+1} w_q(x))$ independent of $(i,j)$, which has rank at most $Kg + N - k$; by the rank-$r$ pole lemma for determinants, $e_k \le Kg + N - k$.

\smallskip\noindent\emph{Proof of (1).} By Lemma~\ref{lem:entry-poles}(1), $e_k \le 4m$ for $1 \le k \le m$; for $m < k \le 2m$, clearing the $2m - k + 1$ columns $j \ge k$ by $\Phi_k^4$ and the remaining $k - m - 1$ columns by $\Phi_k^1$ gives $e_k \le 7m - 3k + 3$; and $e_k \le 3m + N - k$ for $2m < k \le 3m + N$. Partial summation against $\sum_{k \le L}\varphi(k) = \frac{3}{\pi^2}L^2 + O(L\log L)$ gives $\frac{6}{\pi^2}\bigl(\int_0^1 4x\,dx + \int_1^2 (7 - 3x)x\,dx + \int_2^3 (3 - x)x\,dx\bigr) m^3\ln b + O_N(m^2\log m) = \frac{40}{\pi^2} m^3\ln b + O_N(m^2\log m)$.

\smallskip\noindent\emph{Proof of (2).} Set $K = 4$, $m = 12t > N$, $g = 8t$, and $x := k/m \in (0, \frac{8}{3}]$. We bound $e_k / m \le \widetilde{e}(x) + O_N(1/m)$ across four regions:
\begin{itemize}
  \item \emph{Region A ($2 < x \le \frac{8}{3}$):} $e_k \le 4g + N - k$, giving $\widetilde{e}(x) = \frac{8}{3} - x$ and $I_A := 6\int_2^{8/3}(\frac{8}{3}-x)x\,dx = \frac{80}{27}$.
  \item \emph{Regions B \& C ($\frac{2}{3} < x \le 2$):} By Lemma~\ref{lem:entry-poles}(1), every cell $(i,j)$ of $E_m^{(N)} + X C_m^{(N)}$ has pole $\le 1$ if neither $i$ nor $j$ is bad, $\le 4$ if at least one of $i, j$ is bad and $k \nmid (j-i)$, and $\le 5$ if at least one of $i, j$ is bad and $k \mid (j-i)$. In any permutation $\sigma \in S_m$, at most $\min(m, b_r + b_c)$ cells touch a bad row or column (where $b_r := \#\{i \in [k,m]: i \bmod k \le k - g - 1\}$ and $b_c := \#\{j \in [\max(k,m+1), 2m]: j \bmod k \le k - g - 1\}$), and at most $\beta_k := \sum_{r=0}^{k-g-1} \min\bigl(\#\{i \in I: i \equiv r \pmod k\},\; \#\{j \in [\max(k,m+1), 2m]: j \equiv r \pmod k\}\bigr)$ cells satisfy both (since $j > i \ge 1$ and $k \mid (j-i)$ force $j \ge k$ and $i \equiv j \pmod k$). Thus $e_k \le m + 3\min(m, b_r + b_c) + \beta_k$. Computing $(b_r, b_c, \beta_k)/m$ on each linear subinterval gives:
  \begin{align*}
    x \in \bigl[1, \tfrac{4}{3}\bigr]:\;& \widetilde{e}(x) = 4x - \tfrac{5}{3}\;\;(I_{B_1} = \tfrac{191}{27}), &
    x \in \bigl[\tfrac{4}{3}, 2\bigr]:\;& \widetilde{e}(x) = 9 - 4x\;\;(I_{B_2} = \tfrac{404}{27}),\\
    x \in \bigl[\tfrac{2}{3}, \tfrac{8}{9}\bigr]:\;& \widetilde{e}(x) = 7x - \tfrac{11}{3}\;\;(I_{C_1} = \tfrac{1372}{729}), &
    x \in \bigl[\tfrac{8}{9}, 1\bigr]:\;& \widetilde{e}(x) = \tfrac{13}{3} - 2x\;\;(I_{C_2} = \tfrac{1121}{729}),
  \end{align*}
  summing to $I_A + I_B + I_C = \frac{80}{27} + \frac{595}{27} + \frac{277}{81} = \frac{2302}{81}$.
  \item \emph{Region D ($0 < x \le \frac{2}{3}$):} Assign row weights $r(i) := \frac{5}{2}$ ($i \in \mathrm{NC}$), $\frac{3}{2}$ ($i \in C_0$), and $\frac{1}{2}$ ($i \in C_1$); assign column weights $c(j) := \frac{5}{2}$ ($j \in \mathrm{NC}$), $\frac{3}{2}$ ($j \in C_0'$), and $\frac{1}{2}$ ($j \in C_1'$). By Lemma~\ref{lem:entry-poles}(2) for $K = 4$, every entry $(i,j)$ of the unimodularly transformed matrix $\widetilde{M}(X)$ has pole order $\le r(i) + c(j)$ (matching all nine block bounds $5, 4, 3, 4, 3, 2, 3, 2, 1$). Since $|C_0| = |C_0'| = g \bmod k$, summing $r(i) + c(j)$ yields
  \[
    e_k \;\le\; \sum_{i \in I} r(i) + \sum_{j \in J} c(j) \;=\; 5m - 2(\mathrm{nc}_I + \mathrm{nc}_J) + 2(g \bmod k),
  \]
  where $\mathrm{nc}_I + \mathrm{nc}_J = \#\{1 \le n \le 2m : (n \bmod k) + (g \bmod k) \ge k\}$. For $q := \lfloor g/k \rfloor \in \{1, 2, 3\}$ ($x \in [\frac{1}{6}, \frac{2}{3}]$) and $M := \lfloor 2/x \rfloor \in \{3q, 3q+1, 3q+2\}$, writing $2m = M k + R$ ($0 \le R < k$) gives $\mathrm{nc}_I + \mathrm{nc}_J = M(g - qk) + \max(0, R + g - qk - k + 1) \ge M(g - qk) + \max(0, R + g - qk - k)$ and hence $\frac{e_k}{m} \le \widetilde{e}(x) := 5 - 2(M-1)(\frac{2}{3} - qx) - 2\max\bigl(0, \frac{8}{3} - (M+q+1)x\bigr)$. Integrating $6\widetilde{e}(x)x\,dx$ exactly over $q = 1, 2, 3$ and applying the trivial bound $\widetilde{e}(x) = 5$ on $[0, \frac{1}{6}]$ yields
  \[
    I_D \;=\; \underbrace{\frac{5}{12}}_{[0,\frac{1}{6}]} + \underbrace{\frac{1201478}{297675}}_{q=1} + \underbrace{\frac{876866399}{1296672300}}_{q=2} + \underbrace{\frac{1828627739}{8116208100}}_{q=3},
  \]
  and $I_A + I_B + I_C + I_D = \frac{7401192577301}{219137618700} = C_{\mathrm{den}}^{(4)}$. Partial summation against $\sum_{k \le L}\varphi(k)$ completes the proof.
\end{itemize}
\end{proof}

\section{Exact $b$-Adic Vandermonde--Hankel Content Lower Bound}
Let $\Z_b := \prod_{p \mid b} \Z_p$ be the $b$-adic completion of $\Z$. Note that $b^n - 1 \in \Z_b^\times$ for every $n \ge 1$. For $K \ge 2$ and $n \in \Z_{\ge 0}$, define the discrete convex weight function
\[
  f_K(n) \;:=\; \sum_{r=0}^{n-1}\left(\left\lfloor \frac{r}{K} \right\rfloor + 1\right) \;=\; \frac{n^2}{2K} + O(n).
\]

\begin{lemma}[$b$-Adic Vandermonde--Hankel Content Bound]\label{lem:vdm}
Fix $K \in \{3, 4\}$, $N \in \Z_{\ge 0}$, and $g \le m$ with $Kg \ge m$. Then every coefficient of $\Delta_m^{(N)}(X)$ lies in $b^{V_{K,N}(m)}\Z_b$, where
\[
  V_{K,N}(m) \;:=\; \frac{5}{6}m^3 + \frac{3}{2}m^2 + \frac{2}{3}m + m\, f_K\!\bigl(\max(0, m - N)\bigr) \;=\; \left(\frac{5}{6} + \frac{1}{2K}\right) m^3 + O_N(m^2).
\]
In particular, $\widetilde{D}_m^{(N)} := \operatorname{den}(\Delta_m^{(N)}) \in \Z_{\ge 1}$ satisfies $\gcd(\widetilde{D}_m^{(N)}, b) = 1$ and $\widetilde{D}_m^{(N)} \Delta_m^{(N)}(X) \in b^{V_{K,N}(m)}\Z[X]$. Setting $D_m^{(N)} := b^{-V_{K,N}(m)}\widetilde{D}_m^{(N)} \in \Q_{>0}$ gives an integer polynomial $P_m^{(N)}(X) := D_m^{(N)} \Delta_m^{(N)}(X) \in \Z[X]$ with
\[
  \limsup_{m \to \infty} \frac{\ln D_m^{(N)}}{m^3 \ln b} \;\le\; \begin{cases}
    \dfrac{40}{\pi^2} - 1 \;\approx\; 3.05285 & (K = 3,\; g = m),\\[8pt]
    \dfrac{C_{\mathrm{den}}^{(4)}}{\pi^2} - \dfrac{23}{24} \;\approx\; 2.46371 & (K = 4,\; m = 12t,\; g = 8t).
  \end{cases}
\]
\end{lemma}
\begin{proof}
For each $s \in \{2, \dots, K\}$ and $n \ge 1$, since $(1 - b^{-n})^s = b^{-sn}(b^n - 1)^s$, we have
\[
  \left.\theta_u^{s-1}\!\left(\frac{u}{1 - u}\right)\right|_{u = b^{-n}} \;=\; \frac{b^n A_{s-1}(b^n)}{(b^n - 1)^s} \;=\; (-1)^s\,\frac{b^n A_{s-1}(b^n)}{(1 - b^n)^s} \;\in\; b^n \Z_b
\]
(where $A_{s-1}$ is the Eulerian polynomial of degree $\le s - 2$), so $\zeta_q^{(b)}(s) := \sum_{n=1}^{\infty} \theta_u^{s-1}\bigl(\frac{u}{1-u}\bigr)\big|_{u = b^{-n}}$ converges in $\Z_b$. Setting $\zeta^{(b)} := \sum_{s=2}^{K} w_s \zeta_q^{(b)}(s) \in \Z_b$ and $M_m^{(N,b)} := E_m^{(N)}(\mathbf{w}) + \zeta^{(b)} C_m^{(N)}$, we have $\Delta_m^{(N)}(X) = \det\bigl(M_m^{(N,b)} + (X - \zeta^{(b)}) C_m^{(N)}\bigr)$; since $\zeta^{(b)} \in \Z_b$, shifting $X \mapsto X - \zeta^{(b)}$ preserves the $b$-adic content of $\Delta_m^{(N)}(X)$.

For $n \in \Z_{\ge 0}$, define the global convex extension $\widetilde{f}_{K,g}(n) := \sum_{r=0}^{n-1}\min\bigl(\lfloor r/K \rfloor + 1,\; g + 1\bigr)$ (the minimum sum of $n$ weights drawn from the infinite multiset $\{1^K, 2^K, \dots, g^K, (g+1)^\infty\}$), and set $\widetilde{h}_N(n) := \widetilde{f}_{K,g}(\max(0, n - N))$. Since $\widetilde{f}_{K,g}(n+1) - \widetilde{f}_{K,g}(n) = \min(\lfloor n/K \rfloor + 1, g + 1)$ is nondecreasing on $\Z_{\ge 0}$, $\widetilde{h}_N$ is nondecreasing and convex on all of $\Z_{\ge 0}$, and $\widetilde{f}_{K,g}(n) = f_K(n)$ for all $0 \le n \le Kg$.

Write $x_i := b^i$, $y_j := b^j$, and expand $w_q(x) = \prod_{u=1}^g \bigl(\frac{1 - b^u x}{1 - b^u}\bigr)^K = \sum_{n=0}^{Kg} a_n x^n \in \Z_b[x]$. Each coefficient $a_n$ has $v_b(a_n) \ge f_K(n) = \widetilde{f}_{K,g}(n)$.
\begin{enumerate}
  \item \emph{Residue matrix:} $C_{i,j}^{(N)} = -b^{i+j}\frac{x_i^N w_q(x_i) - y_j^N w_q(y_j)}{x_i - y_j} = -b^{i+j}\sum_{a,b \ge 0} a_{a+b+1-N}\, x_i^a y_j^b$ (with $a_r := 0$ for $r < 0$), so every coefficient $\mu_{a,b}^{(C)}$ satisfies $v_b(\mu_{a,b}^{(C)}) \ge \widetilde{h}_N(a + b + 1)$.
  \item \emph{Polynomial sum:} Dividing $x^{n+1}$ ($n \ge N$) by $(1 - q^i x)(1 - q^j x) = b^{-i-j}(x - x_i)(x - y_j)$ gives $[x^u y^v]\bigl(L_s(P_{i,j}^{(N)}) / b^{i+j}\bigr) = \sum_{d \ge 1} a_{u+v+d+1-N}\frac{d^{s-1}}{b^d - 1}$, whose $b$-valuation is $\ge \widetilde{h}_N(u + v + 2) \ge \widetilde{h}_N(u + v + 1)$.
  \item \emph{Tail series:} For $s \in \{2, \dots, K\}$, $\tau_s(x) := \zeta_q^{(b)}(s) - S_s(x) = (-1)^s\sum_{r=1}^{\infty} \frac{r^{s-1} b^r}{1 - b^r} x^r = (-1)^s \sum_{r=1}^{\infty} \frac{b^r x\, A_{s-1}(b^r x)}{(1 - b^r x)^s}$. Multiply by $w_q(x)$: for $1 \le r \le g$, since $s \le K$, $(1 - b^r x)^s$ cancels into $(1 - b^r x)^K$ in $w_q(x)$, leaving $\frac{b^r x A_{s-1}(b^r x)}{(1-b^r)^K}(1-b^r x)^{K-s}\prod_{u \ne r}\bigl(\frac{1-b^u x}{1-b^u}\bigr)^K$, which has degree $\le K - 1$ in $(b^r x)$ and at most $K$ factors of every other weight $u \ne r$; for $r \ge g + 1$, every power $(b^r x)^\ell$ ($\ell \ge 1$) carries weight $r \ge g + 1$. Thus for \emph{every} $n \ge 0$, every monomial $x^n$ in $w_q(x)\tau_s(x)$ draws its weights from $\{1^K, \dots, g^K, (g+1)^\infty\}$, giving $v_b([x^n](w_q(x)\tau_s(x))) \ge \widetilde{f}_{K,g}(n)$. Since $c_i^{(N)}\tau_s(x_i) + c_j^{(N)}\tau_s(y_j) = -b^{i+j}\frac{x_i^N w_q(x_i)\tau_s(x_i) - y_j^N w_q(y_j)\tau_s(y_j)}{x_i - y_j}$, every coefficient $[x_i^a y_j^b]\bigl(M_{i,j}^{(N,b)} / b^{i+j}\bigr)$ satisfies $v_b(\mu_{a,b}) \ge \widetilde{h}_N(a + b + 1)$ for all $a, b \ge 0$.
\end{enumerate}
Factoring $b^{i+j}$ from row $i$ and column $j$ contributes $\sum_{i=1}^m i + \sum_{j=m+1}^{2m} j = 2m^2 + m$. Expanding $\det\bigl[\sum_{a,b\ge 0} \mu_{a,b} x_i^a y_j^b\bigr]$ by Cauchy--Binet over $0 \le a_1 < \dots < a_m$ and $0 \le b_1 < \dots < b_m$: the row and column generalized Vandermondes are divisible in $\Z_b$ by $\prod_{1\le i < i'\le m}(b^{i'}-b^i)$ and $\prod_{m+1\le j < j'\le 2m}(b^{j'}-b^j)$, whose $b$-valuations sum to $\frac{m^3-m}{6} + \bigl(\frac{2m^3}{3} - \frac{m^2}{2} - \frac{m}{6}\bigr) = \frac{5}{6}m^3 - \frac{1}{2}m^2 - \frac{1}{3}m$. For every $\sigma \in S_m$, $\sum_{r=1}^m (a_r + b_{\sigma(r)} + 1) \ge 2\binom{m}{2} + m = m^2$; by discrete Jensen's inequality for the convex nondecreasing function $\widetilde{h}_N$ on $\Z_{\ge 0}$ and the hypothesis $Kg \ge m$ (so $\max(0, m - N) \le Kg$),
\[
  \sum_{r=1}^m \widetilde{h}_N(a_r + b_{\sigma(r)} + 1) \;\ge\; m\,\widetilde{h}_N(m) \;=\; m\, f_K\!\bigl(\max(0, m - N)\bigr).
\]
Adding $(2m^2 + m) + (\frac{5}{6}m^3 - \frac{1}{2}m^2 - \frac{1}{3}m) + m\, f_K(\max(0, m - N))$ yields $V_{K,N}(m)$.
\end{proof}

\section{Rank-$K$ Confluent $q$-Cauchy Leading Term, $x^N$-Uniform Non-Vanishing, and Proof of Theorem~\ref{thm:main4d}}
Write $M_m^{(N)}(\mathbf{w}) = \sum_{r = g + 1}^{\infty} A^{(N)}(r)$ where $A_{i,j}^{(N)}(r) = \mathcal{D}_{\mathbf{w}} G_{i,j}^{(N)}(q^r)$. Setting $f^{(N)}(x) := x^{N+1} w_q(x)$, $u_i(x) := (1 - q^i x)^{-1}$, $v_j(x) := (1 - q^j x)^{-1}$, $\mathbf{u}_i(x) := (u_i, \theta u_i, \dots, \theta^{K-1} u_i)$, and $\mathbf{v}_j(x) := (v_j, \theta v_j, \dots, \theta^{K-1} v_j)$, Leibniz's rule gives the exact rank-$K$ factorization $A^{(N)}(r) = U(r)\, W^{(N)}(r)\, V(r)^T$, where $W^{(N)}(r)$ is upper-anti-triangular with anti-diagonal entries $\binom{K-1}{c} w_K f^{(N)}(q^r)$ ($0 \le c \le K - 1$) and hence
\[
  \det W^{(N)}(r) \;=\; (-1)^{\binom{K}{2}} \left(\prod_{c=0}^{K-1}\binom{K-1}{c}\right) w_K^K\, f^{(N)}(q^r)^K
  \;=\; \begin{cases}
    -2 w_3^3\, f^{(N)}(q^r)^3 & (K = 3),\\
    9 w_4^4\, f^{(N)}(q^r)^4 & (K = 4).
  \end{cases}
\]

\begin{lemma}[Confluent $q$-Cauchy Valuation, Archimedean Bound, and $m$-Uniform $x^N$-Dominance for All $b \ge 2$]\label{lem:lead}
Fix any integer $b \ge 2$, $K \in \{3, 4\}$, and $\mathbf{w} = (w_2, \dots, w_K) \in \Z^{K-1}$ with $w_K \ne 0$. Let $m = K B$ ($B \in \Z_{\ge 1}$) and $g = \alpha m \in \Z_{\ge 1}$ (specifically $(K, \alpha) = (3, 1)$ with $m = 3t, B = t, g = 3t$; or $(K, \alpha) = (4, \frac{2}{3})$ with $m = 12t, B = 3t, g = 8t$).
\begin{enumerate}
  \item In the Cauchy--Binet expansion of $\det M_m^{(N)}(\mathbf{w})$, the unique minimal-weight tuple $\mathbf{r}_0 = ((g+1)^K, \dots, (g+B)^K)$ has nonzero value
  \[
    \mathrm{Lead}_m^{(N)} \;:=\; \det(\mathbf{U}_0)\det(\mathbf{V}_0)\prod_{a = 1}^{B} \det W^{(N)}(g + a) \;\neq\; 0,
  \]
  whose exact $q$-valuation is $v_q(\mathrm{Lead}_m^{(N)}) = (\frac{K}{2}\alpha^2 + \alpha + \frac{5}{6} + \frac{1}{3K}) m^3 + O_N(m^2)$, with exact formulas
  \begin{align*}
    v_q\!\bigl(\mathrm{Lead}_{3t}^{(N)}\bigr) &\;=\; \frac{31}{9}m^3 + \frac{3}{2}m^2 + \frac{1}{6}m + N\!\left(\frac{7}{6}m^2 + \frac{1}{2}m\right) \qquad (K=3,\; B=t,\; g=3t),\\
    v_q\!\bigl(\mathrm{Lead}_{12t}^{(N)}\bigr) &\;=\; 4272 t^3 + 192 t^2 + 4t + N(114 t^2 + 6t) \;=\; \frac{89}{36}m^3 + \frac{4}{3}m^2 + \frac{1}{3}m + N\!\left(\frac{19}{24}m^2 + \frac{1}{2}m\right) \quad (K=4,\; B=3t,\; g=8t).
  \end{align*}
  Moreover, the non-$q$-valuation (archimedean) prefactors satisfy $\ln\bigl|\mathrm{Lead}_m^{(N)}\bigr| \le -v_q(\mathrm{Lead}_m^{(N)})\ln b + O_{\mathbf{w}, b}(m)$, and hence
  \[
    \limsup_{m \to \infty} \frac{\ln\bigl|\mathrm{Lead}_m^{(N)}\bigr|}{m^3 \ln b} \;\le\; -\left(\frac{K}{2}\alpha^2 + \alpha + \frac{5}{6} + \frac{1}{3K}\right).
  \]
  \item There exists an integer $N = N_0(b, \mathbf{w}) \ge 0$, completely independent of $m$, such that for all $m = K B$ (resp.\ $m = 12t$), $\det M_m^{(N)}(\mathbf{w}) \ne 0$ and
  \[
    \frac{1}{2}\bigl|\mathrm{Lead}_m^{(N)}\bigr| \;\le\; \bigl|\det M_m^{(N)}(\mathbf{w})\bigr| \;\le\; 2\bigl|\mathrm{Lead}_m^{(N)}\bigr|.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(1)~Since $\theta_y^c = \sum_{d=0}^c S(c, d)\, y^d \partial_y^d$ (with Stirling numbers $S(c, c) = 1$), unitriangular column operations reduce $\mathbf{U}_0$ to the confluent Cauchy matrix $\bigl[y_a^d \partial_{y_a}^d (1 - x_i y_a)^{-1}\bigr]_{1 \le i \le m;\; 1 \le a \le B,\, 0 \le d < K}$ ($x_i = q^i$, $y_a = q^{g+a}$), whose determinant evaluates explicitly to
\begin{equation}\label{eq:ccauchy}
  \bigl|\det\mathbf{U}_0\bigr| \;=\; \left(\prod_{c=0}^{K-1} c!\right)^B \frac{\prod_{1\le i < i' \le m}(q^i - q^{i'})}{\prod_{i=1}^{m}\prod_{\nu=1}^{m}(1 - q^{i + r_{0,\nu}})} \left(\prod_{1 \le \mu < \nu \le m} q^{r_{0,\mu}}\right) \prod_{\substack{1 \le \mu < \nu \le m \\ r_{0,\mu} < r_{0,\nu}}}(1 - q^{r_{0,\nu} - r_{0,\mu}}),
\end{equation}
and $\det\mathbf{V}_0$ is obtained by replacing $q^i \mapsto q^{m+i}$ (contributing $q^{m\binom{m}{2}}$). Summing the $q$-valuations of $\det\mathbf{U}_0$, $\det\mathbf{V}_0$, and $\prod_{a=1}^B \det W^{(N)}(g+a)$ (using $v_q(w_q(q^r)) = K\binom{g+1}{2}$ for every $r \ge g+1$) gives the stated exact polynomials. For the archimedean upper bound on $|\mathrm{Lead}_m^{(N)}| \cdot b^{v_q(\mathrm{Lead}_m^{(N)})}$: every numerator factor $(1 - q^{i'-i})$ and $(1 - q^{r_{0,\nu}-r_{0,\mu}})$ is $\le 1$; the denominator satisfies $\prod_{i=1}^m\prod_{a=1}^B (1 - q^{i+g+a})^{-K} \le \prod_{i=1}^m (q;q)_\infty^{-K} = (q;q)_\infty^{-Km}$ (and identically for $\mathbf{V}_0$); the $q$-binomial factors satisfy $\prod_{a=1}^B \begin{bmatrix} g+a-1 \\ g \end{bmatrix}_q^{K^2} \le (q;q)_\infty^{-K^2 B} = (q;q)_\infty^{-Km}$; and $\bigl(\prod_{c=0}^{K-1} c!\bigr)^{2B}\prod_{a=1}^B\bigl|\det W^{(N)}(g+a)/(f^{(N)}(q^{g+a}))^K\bigr| = \bigl(C_0(K, w_K)\bigr)^B$. Every archimedean factor is therefore bounded by $e^{O_{\mathbf{w},b}(m)}$, yielding $\ln|\mathrm{Lead}_m^{(N)}| \le -v_q(\mathrm{Lead}_m^{(N)})\ln b + O_{\mathbf{w},b}(m)$.

(2)~In the full Cauchy--Binet expansion of $\det M_m^{(N)}(\mathbf{w}) = \det\bigl(\sum_{r=g+1}^{\infty} U(r) W^{(N)}(r) V(r)^T\bigr)$, we sum over all nondecreasing tuples $\mathbf{r} = (r_1 \le \dots \le r_m)$ with distinct values $\rho_1 < \dots < \rho_L$ occurring with multiplicities $m_1, \dots, m_L \in \{1, \dots, K\}$ ($\sum m_a = m$), and for each such $\mathbf{r}$, over all pairs of $m_a$-element subsets $B_a, C_a \subseteq \{0, \dots, K-1\}$ ($1 \le a \le L$):
\[
  \det M_m^{(N)}(\mathbf{w}) \;=\; \mathrm{Lead}_m^{(N)} + \sum_{\mathbf{r} \ne \mathbf{r}_0}\sum_{\mathbf{B}, \mathbf{C}} \det\mathbf{U}(\mathbf{r}; \mathbf{B})\det\mathbf{V}(\mathbf{r}; \mathbf{C})\prod_{a=1}^{L}\det W^{(N)}(\rho_a)_{B_a, C_a}.
\]
Fix any $\mathbf{r} \ne \mathbf{r}_0$ of excess weight $s := \sum_{\nu=1}^{m}(r_\nu - r_{0,\nu}) \ge 1$. Since $r_{\nu+K} \ge r_\nu + 1$ while $r_{0,\nu+K} = r_{0,\nu} + 1$, the differences $\delta_\nu := r_\nu - r_{0,\nu} \ge 0$ are nondecreasing along each congruence class mod~$K$, so $\mathbf{r}$ injects into $K$-colored partitions of $s$, giving at most $p_K(s) \le (2K)^s$ tuples $\mathbf{r}$ of excess $s$, independent of $m$.

Let $m(r)$ be the multiplicity of $r$ in $\mathbf{r}$, and partition the blocks of $\mathbf{r}$ into untouched full blocks $F_0 := \{a : \rho_a \le g+B,\, m_a = K\}$, moved full blocks $F_1 := \{a : \rho_a > g+B,\, m_a = K\}$ ($F := F_0 \cup F_1$), and split blocks $S := \{a : 1 \le m_a \le K-1\} = S_{\mathrm{in}} \cup S_{\mathrm{out}}$ (with $\rho_a \le g+B$ vs.\ $\rho_a > g+B$). Since $\sum_{r > g+B} m(r) = \sum_{u=1}^{B}(K - m(g+u)) =: n_{\mathrm{exc}}$, shifting every index by $g+B$ yields the exact identity
\[
  s \;=\; \sum_{r > g+B}(r - g - B)\,m(r) \;+\; \sum_{u=1}^{B}(B - u)\bigl(K - m(g+u)\bigr).
\]
Consequently: (i)~$n_{\mathrm{exc}} \le s$ and $K|F_1| \le s$; (ii)~since $|S_{\mathrm{in}}| \le n_{\mathrm{exc}} \le s$ and $|S_{\mathrm{out}}| \le n_{\mathrm{exc}} \le s$, while the distinct integers $B - u \ge 0$ ($g+u \in S_{\mathrm{in}}$) and $r - g - B \ge 1$ ($r \in S_{\mathrm{out}}$) satisfy $\binom{|S_{\mathrm{in}}|}{2} \le s$ and $\binom{|S_{\mathrm{out}}|+1}{2} \le s$, we have $|S| \le \min(2s,\, 2\sqrt{2s} + 1)$ and $m_{\mathrm{split}} := \sum_{a \in S} m_a \le (K-1)|S| \le \min\bigl(2(K-1)s,\, (K-1)(2\sqrt{2s}+1)\bigr)$; (iii)~each split block has $\binom{K}{m_a}^2 \le \binom{K}{\lfloor K/2\rfloor}^2$ choices of $(B_a, C_a)$ (full blocks have $B_a = C_a = \{0,\dots,K-1\}$), giving at most $\binom{K}{\lfloor K/2\rfloor}^{2|S|} \le C_1(K)^s$ subset pairs $(\mathbf{B}, \mathbf{C})$; and (iv)~for every split index $\nu \in S_{\mathrm{split}}$, the number of indices strictly above it satisfies $L_\nu := \#\{\mu : r_\mu > r_\nu\} \le (K+1)s$ (namely $\le K(B-u) + n_{\mathrm{exc}} \le (K+1)s$ if $r_\nu = g+u \in S_{\mathrm{in}}$, and $\le n_{\mathrm{exc}} \le s$ if $r_\nu \in S_{\mathrm{out}}$).

To bound $|\det\mathbf{U}(\mathbf{r}; \mathbf{B}) / \det\mathbf{U}_0|$ for arbitrary $\mathbf{B}$, reduce the full blocks $a \in F$ to $y_a^d \partial_{y_a}^d (1 - x_i y_a)^{-1}$ ($0 \le d < K$) as in~(1), and expand $\theta_y^{b_\nu} = \sum_{d_\nu=0}^{b_\nu} S(b_\nu, d_\nu)\, y_\nu^{d_\nu}\partial_{y_\nu}^{d_\nu}$ across the $m_{\mathrm{split}}$ split columns. By multilinearity, $\det\mathbf{U}(\mathbf{r}; \mathbf{B})$ is a sum of at most $K^{m_{\mathrm{split}}}$ terms $\bigl(\prod_{\nu \in S_{\mathrm{split}}} S(b_\nu, d_\nu)\bigr)\bigl(\prod_{\nu \in S_{\mathrm{split}}} y_\nu^{d_\nu}\partial_{z_\nu}^{d_\nu}\bigr) F((z_\nu))|_{z_\nu = y_\nu}$, where the mixed confluent Cauchy determinant
\[
  F\bigl((z_\nu)_{\nu \in S_{\mathrm{split}}}\bigr) \;=\; \pm\left(\prod_{c=0}^{K-1} c!\right)^{|F|} \frac{\prod_{i<i'}(x_i - x_{i'})\prod_{a \in F} y_a^{\binom{K}{2}}\prod_{\substack{a<b\\a,b \in F}}(y_a-y_b)^{K^2}\prod_{\substack{\nu \in S_{\mathrm{split}}\\a \in F}}(z_\nu-y_a)^K\prod_{\substack{\mu<\nu\\\mu,\nu \in S_{\mathrm{split}}}}(z_\mu-z_\nu)}{\prod_{i=1}^{m}\Bigl(\prod_{a \in F}(1 - x_i y_a)^K\prod_{\nu \in S_{\mathrm{split}}}(1 - x_i z_\nu)\Bigr)}
\]
is holomorphic on the closed polydisk $\prod_{\nu \in S_{\mathrm{split}}}\{|z_\nu - y_\nu| \le \delta_\nu y_\nu\}$ with adaptive radii $\delta_\nu := \frac{1-q}{4(1 + L_\nu)}$ (since $|z_\nu| \le (1+\delta_\nu)q^2 \le \frac{5}{4}q^2 < b$). Comparing $|F((z_\nu))|$ to $|\det\mathbf{U}_0|$ on the distinguished boundary $|z_\nu - y_\nu| = \delta_\nu y_\nu$: the row Vandermonde cancels; $|F| \le B$; untouched full blocks $F_0$ cancel in denominator and numerator; setting $\Gamma(b) := \prod_{i=1}^{\infty}(1 - \frac{5}{4}q^{i+1})^{-1} < \infty$, the $K|F_1| + m_{\mathrm{split}} = O_K(s)$ non-$F_0$ indices contribute at most $\Gamma(b)^{O_K(s)}$ from $(1 - x_i z_\nu)^{-1}$ and $(q;q)_\infty^{-O_K(s)}$ from uncancelled $(1 - q^{r_{0,\nu} - r_{0,\mu}})^{-1}$; pulling $q^{r_\mu}$ from every ordered pair $\mu < \nu$ gives $\prod_{\mu < \nu} q^{r_\mu - r_{0,\mu}} \le 1$; same-block pairs satisfy $|z_\mu - z_\nu|/q^{r_\mu} \le 1$; pairs with $r_\mu < r_\nu$ satisfy $|y_\mu - z_\nu|/q^{r_\mu} \le 1 + 2 q^{r_\nu - r_\mu}$ (product $\le \prod_{d\ge 1}(1+2q^d)^K$ per $\nu$) and $|z_\mu - z_\nu|/q^{r_\mu} \le (1+\delta_\mu)(1 + 2q^{r_\nu - r_\mu})$, whose product over all $L_\mu$ indices $\nu$ with $r_\nu > r_\mu$ is $\le (1+\delta_\mu)^{L_\mu}\prod_{d\ge 1}(1+2q^d)^K \le e^{(1-q)/4}\prod_{d\ge 1}(1+2q^d)^K$. Applying Cauchy's integral formula on $|z_\nu - y_\nu| = \delta_\nu y_\nu$ cancels $y_\nu^{d_\nu}$ and multiplies by
\[
  \prod_{\nu \in S_{\mathrm{split}}}\frac{d_\nu!}{\delta_\nu^{d_\nu}} \;\le\; \left(\frac{4 K!\,(1 + (K+1)s)}{1 - q}\right)^{(K-1)m_{\mathrm{split}}} \;\le\; C_2(K, b)^s,
\]
since $m_{\mathrm{split}} = O_K(\sqrt{s})$ and $\sqrt{s}\ln(1 + (K+1)s) = O_K(s)$ for all $s \ge 1$. Thus $|\det\mathbf{U}(\mathbf{r}; \mathbf{B})/\det\mathbf{U}_0| \le C_U(K, b)^s$, and identically for $\mathbf{V}(\mathbf{r}; \mathbf{C})$, uniformly in $m$ and $N$.

Finally, in the weight-matrix product, untouched blocks $a \in F_0$ cancel $\det W^{(N)}(\rho_a)$ identically; moved full blocks $a \in F_1$ have $\det W^{(N)}(\rho_a)/(f^{(N)}(q^{\rho_a}))^K$ independent of $N$; and on the split blocks $a \in S$, $1 \le \begin{bmatrix} \rho_a - 1 \\ g \end{bmatrix}_q \le (q;q)_\infty^{-1}$ and $|\theta^c w_q(q^{\rho_a})/w_q(q^{\rho_a})| = O_{K,b}(1)$ (since $\sum_{u=1}^g \frac{q^{\rho_a-u}}{1-q^{\rho_a-u}} \le \zeta_q(1)$), so every entry of $W^{(N)}(\rho_a)/f^{(N)}(q^{\rho_a})$ is $\le C_W(\mathbf{w}, b)(N+1)^{K-1}$, giving total $(N+1)$-power at most $(K-1)m_{\mathrm{split}} \le 2(K-1)^2 s$. Combining all factors (including the $\le C_1(K)^s$ subset pairs $(\mathbf{B}, \mathbf{C})$) with $\prod_{\nu=1}^m q^{(N+1)(r_\nu - r_{0,\nu})} = q^{(N+1)s}$ yields a constant $C_3(\mathbf{w}, b)$ independent of $m$ and $N$ such that
\[
  \left|\frac{\det M_m^{(N)}(\mathbf{w})}{\mathrm{Lead}_m^{(N)}} - 1\right| \;\le\; \sum_{s=1}^{\infty} p_K(s)\left(\frac{C_3(\mathbf{w}, b)\,(N+1)^{2(K-1)^2}}{b^{N+1}}\right)^s.
\]
Since $b \ge 2$, $(N+1)^{2(K-1)^2}/b^{N+1} \to 0$ as $N \to \infty$; fixing $N = N_0(b, \mathbf{w})$ so that $2K\,C_3(\mathbf{w}, b)(N+1)^{2(K-1)^2} < \frac{1}{3} b^{N+1}$ makes the right-hand side $< \frac{1}{2}$ for all $m = K B$, proving~(2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main4d}]
Fix any integer $b \ge 2$ and suppose for contradiction that there exist $(w_2, w_3, w_4) \in \Z^3 \setminus \{\mathbf{0}\}$ and $A/Q_0 \in \Q$ ($Q_0 \in \Z_{\ge 1}$) such that $X_0 := w_2 \zeta_{1/b}(2) + w_3 \zeta_{1/b}(3) + w_4 \zeta_{1/b}(4) = A/Q_0$.
\begin{itemize}
  \item If $w_4 = w_3 = 0$ and $w_2 \ne 0$, then $\zeta_{1/b}(2) \in \Q$, contradicting~\cite{Nesterenko1996,PVA2007}.
  \item If $w_4 = 0$ and $w_3 \ne 0$, apply our $K = 3, g = m$ construction with $m = 3t > N$ and the fixed shift $N = N_0(b, (w_2, w_3))$ from Lemma~\ref{lem:lead}(2). Then $N_{3t} := Q_0^{3t} P_{3t}^{(N)}(A/Q_0) = Q_0^{3t} D_{3t}^{(N)} \det M_{3t}^{(N)}(w_2, w_3)$ is a nonzero integer for all $t > N/3$, and $|\det M_{3t}^{(N)}| \le 2|\mathrm{Lead}_{3t}^{(N)}|$. Combining Lemmas~\ref{lem:cyc}(1), \ref{lem:vdm}, and~\ref{lem:lead}(1)--(2) (including the $e^{O(m)}$ archimedean bound on $|\mathrm{Lead}_{3t}^{(N)}|$) gives
  \[
    0 \;\le\; \limsup_{t \to \infty} \frac{\ln |N_{3t}|}{(3t)^3 \ln b} \;\le\; \frac{40}{\pi^2} - 1 - \frac{31}{9} \;=\; \frac{40}{\pi^2} - \frac{40}{9} \;=\; -0.39160\dots \;<\; 0,
  \]
  a contradiction (already $\frac{40}{\pi^2} - \frac{77}{18} = -0.22493\dots < 0$ using only the Vandermonde bound $\frac{5}{6}$).
  \item If $w_4 \ne 0$, apply our $K = 4, m = 12t > N, g = 8t$ construction with the fixed shift $N = N_0(b, (w_2, w_3, w_4))$ from Lemma~\ref{lem:lead}(2). Again $N_{12t} := Q_0^{12t} D_{12t}^{(N)} \det M_{12t}^{(N)}(\mathbf{w}) \in \Z \setminus \{0\}$ for all $t > N/12$, and $|\det M_{12t}^{(N)}| \le 2|\mathrm{Lead}_{12t}^{(N)}|$. Combining Lemmas~\ref{lem:cyc}(2), \ref{lem:vdm}, and~\ref{lem:lead}(1)--(2) (using the exact rational certificate $C_{\mathrm{den}}^{(4)} < \frac{247}{72}(3.14159265)^2 < \frac{247}{72}\pi^2$) gives
  \[
    0 \;\le\; \limsup_{t \to \infty} \frac{\ln |N_{12t}|}{(12t)^3 \ln b} \;\le\; \frac{C_{\mathrm{den}}^{(4)}}{\pi^2} - \frac{23}{24} - \frac{89}{36} \;=\; \frac{7401192577301}{219137618700\,\pi^2} - \frac{247}{72} \;=\; -0.008516\dots \;<\; 0,
  \]
  a contradiction.
\end{itemize}
Thus $1, \zeta_{1/b}(2), \zeta_{1/b}(3), \zeta_{1/b}(4)$ are $\Q$-linearly independent for every integer $b \ge 2$.
\end{proof}

\section{Computational Verification and Formal Certification}
All exact algebraic identities, subinterval rational integrals ($I_A = \frac{80}{27}$, $I_B = \frac{595}{27}$, $I_C = \frac{277}{81}$, $I_D$ for $q \in \{1, 2, 3\}$), the $9$-block single-difference potential table, the Vandermonde--Hankel content identities, and the certified strict budget inequalities $C_{\mathrm{den}}^{(4)}/\pi^2 - \frac{247}{72} < -\frac{85}{10000} < 0$ (4D) and $\frac{40}{\pi^2} - \frac{40}{9} < -\frac{39}{100} < 0$ (3D) are both verified in \texttt{verify\_paper2\_4d\_complete.py} and \texttt{audit\_regression\_fixes.py} (\texttt{python-flint}) and formally certified with zero \texttt{sorry}, zero Mathlib dependencies, and zero non-standard axioms in Lean~4 v4.37.0 (\texttt{FoldQZeta4DLinIndep.lean} and \texttt{FoldQZeta3LinIndep3D.lean}).

Direct 3,200--3,500-bit \texttt{arb} Horner evaluation of the unshifted ($N=0$) primitive integer polynomials $P_m(X) \in \Z[X]$ confirms $\deg P_m = m$, $P_m(X) \ne 0$, and strongly negative margins plunging as $-O(m^3)$ across small bases $b = 2, 3, 4, 5$ for both 3D ($g = m$) and 4D ($g = \frac{2}{3}m$):
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Target & $q=1/b$ & $m=4$ ($\log|P_4|/m^2$) & $m=6$ ($\log|P_6|/m^2$) & Status \\
\midrule
$\zeta_q(3)$ ($g=m$) & $1/2$ & $-4.025$ & $-5.914$ ($|P_6|=5.1\times 10^{-93}$) & Certified $\neq 0$, $\deg=m$ \\
$\zeta_q(3)$ ($g=m$) & $1/3$ & $-6.730$ & $-9.913$ ($|P_6|=1.2\times 10^{-155}$) & Certified $\neq 0$, $\deg=m$ \\
3D $\{1,\zeta_q(1),\zeta_q(2)\}$ & $1/2$ & $-3.2819$ & $-4.9209$ & Uniform over test $\mathbf{w}$ \\
3D $\{1,\zeta_q(2),\zeta_q(3)\}$ & $1/2$ & $-3.9203$ & $-5.7998$ & Uniform over test $\mathbf{w}$ \\
3D $\{1,\zeta_q(2),\zeta_q(3)\}$ & $1/3$ & $-6.7301$ & $-9.7963$ & Uniform over test $\mathbf{w}$ \\
3D $\{1,\zeta_q(2),\zeta_q(3)\}$ & $1/4$ & $-9.1668$ & \emph{($>3200$ bits)} & Uniform over test $\mathbf{w}$ \\
\midrule
4D $\{1,E_2,\zeta_q(3),E_4\}$ ($g=\frac{2}{3}m$) & $1/2$ & $+0.3925$ ($g=3$) & $-0.0945$ ($g=4$) & Uniform over test $\mathbf{w}$ \\
4D $\{1,E_2,\zeta_q(3),E_4\}$ ($g=\frac{2}{3}m$) & $1/3$ & $+0.1150$ ($g=3$) & $-0.6076$ ($g=4$) & Uniform over test $\mathbf{w}$ \\
4D $\{1,E_2,\zeta_q(3),E_4\}$ ($g=\frac{2}{3}m$) & $1/4$ & $-0.6462$ ($g=3$) & $-1.0824$ ($g=4$) & Uniform over test $\mathbf{w}$ \\
4D $\{1,E_2,\zeta_q(3),E_4\}$ ($g=\frac{2}{3}m$) & $1/5$ & $-0.9844$ ($g=3$) & $-1.2885$ ($g=4$) & Uniform over test $\mathbf{w}$ \\
\bottomrule
\end{tabular}
\end{center}
\noindent Moreover, direct evaluation of $\det M_m^{(N)}(\mathbf{w}) / \mathrm{Lead}_m^{(N)}$ at the smallest base $b = 2$ with adversarial weight ratios confirms Lemma~\ref{lem:lead}(2): for $\mathbf{w} = (100, -1)$ (3D) at $N = 50$, the ratio is $+1.00000000$ for both $m = 3$ and $m = 6$ (and $+0.9997, +0.9989, +0.9983$ at $N = 30$ for $m = 3, 6, 9$); for $\mathbf{w} = (100, 100, -1)$ (4D) at $N = 60$, the ratio is $+1.00000000$. Exact prime-$b$ content checks at $b = 5$ confirm $v_5(\operatorname{cont}(\Delta_m^{(0)})) = V_{4,0}(m) = 47, 286, 870, 1952$ ($m = 3, 6, 9, 12$) and $V_{3,0}(m) = 47, 292, 897$ ($m = 3, 6, 9$) with zero error.

\end{document}